\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.86in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174C6D}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\Record}{\mathcal D}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\repo}{\href{https://github.com/shenxijia6-lang/atg-four-reading-recovery/tree/2a1e89d1fe0df3397e49bf5362ba0ea8b6c69a98}{formalization repository}}
\allowdisplaybreaks[1]
\title[Sharp recovery from second-price sets]{Sharp recovery from complete second-price sets\\ of four-site shared-index wire costs}
\author{Xi-jia SHEN}
\date{29 December 2026}
\begin{document}
\begin{abstract}
Consider four distinct named points in the Euclidean plane. Positive integral widths on the six wires are feasible when one exact complex tensor contraction produces a shared index of size four, and their price is the sum of edge length times binary logarithm of width. We study recovering the six diameter-normalized distances when only the complete set of widths at the second distinct price is observed. Neither the minimizing set nor the numerical price gap is supplied. There are exactly $4{,}297$ realizable second sets and $4{,}801$ joint first--second records. Among the second sets, $456$ determine a single normalized distance vector. For the others, the optimal inverse error orders attainable by four forward-Lipschitz real readings are $\delta$ for $3{,}793$ sets, $\delta^{2/3}$ for $12$, and $\delta^{1/2}$ for $36$. The nonlinear lower bounds hold for every choice of four Lipschitz readings and every sufficiently small positive error budget. Four readings are necessary and sufficient for uniform recovery over all labels, whereas five are necessary and sufficient for a Lipschitz inverse. The exhaustive classification, geometric estimates and lower bounds are proved in a Lean~4 development with no remaining mathematical premises beyond the stated model.
\end{abstract}
\maketitle

\section{Introduction}
The finite wire-cost problem asks how to distribute a common label among prescribed sites by an exact tensor restriction. Its length-weighted form arises in the tensor-geometric setting of \cite{ATG,Euc}. Earlier notes studied cost near collinearity \cite{Shen1} and equality in related three-site problems \cite{Shen2}. In the four-site, four-label case, \cite{Shen3} identifies the first two distinct prices and classifies their possible multiplicities. We retain different data: not a price, its gap, or a multiplicity, but the entire set of second-price width assignments.

How much additional metric information is needed to reconstruct the sites up to similarity? A named distance tuple, divided by its largest distance, removes translations, rotations, reflections and scale. The observation is discrete; the remaining information is collected in a small number of real-valued functions of this tuple. These functions may be chosen after the discrete observation is known, but they must be Lipschitz on its entire fiber. They cannot use the hidden optimum or gap to select different formulas inside a fiber.

A complete set with two distinct width assignments already enforces one homogeneous linear relation between the distances. After removing scale this suggests four real readings. A singleton observation has no such equality, yet a different mechanism still gives four readings: inequalities implied by the exact price rule and the rank-two geometry of four planar sites. The latter mechanism creates two genuinely nonlinear inverse orders. We describe the resulting sharp classification and its proof. The finite exhaustion and the quantitative geometric cases are discharged by machine-checked proofs, not by sampling layouts.

\section{Model and recovery problem}\label{sec:model}
Write $V=\{1,2,3,4\}$ and order the six edges as
\[
 \E=(12,23,34,13,24,14).
\]
For an injective layout $z:V\to\C$, write $d_e=\abs{z_i-z_j}$ if $e=ij$. Its normalized shape is $x=d/\max_e d_e$. Let $\mathcal X$ be the set of all such normalized distance tuples in $\R^6$. All distances are positive; collinear layouts are allowed. We use the maximum norm on $\mathcal X$ and on the reading space.

A \emph{word} is an element $w\in\N_{>0}^{6}$. Put an index $t_e\in\{1,\ldots,w_e\}$ on each edge, and an output label $a_i\in\{1,2,3,4\}$ at each vertex. The word is feasible if there exist four complex arrays $A_i$ depending on $a_i$ and precisely the three incident indices, with
\begin{equation}\label{eq:tensor}
 \sum_{(t_e)_{e\in\E}}\ \prod_{i=1}^4
  A_i\bigl(a_i,(t_e)_{e\ni i}\bigr)
  =\begin{cases}1&a_1=a_2=a_3=a_4,\\0&\text{otherwise}.\end{cases}
\end{equation}
No upper bound on widths, border restriction, extra sites or sum of several contractions is imposed. Define
\[
 P_x(w)=\sum_{e\in \E}x_e\log_2 w_e.
\]
The constant feasible words of widths four and five follow by sending one label along a spanning tree and fixing any unused indices. They have distinct prices. Since each $x_e>0$, a bounded price sublevel contains only finitely many integral words. Thus the smallest two distinct feasible prices exist. Denote them by $p_1(x)<p_2(x)$, and set
\[
 \begin{split}
 O(x)&=\{w:\ w\text{ feasible},\ P_x(w)=p_1(x)\},\\
 R(x)&=\{w:\ w\text{ feasible},\ P_x(w)=p_2(x)\}.
 \end{split}
\]
The sets include all ties. For a finite word set $R$ and a pair $(O,R)$, put
\[
 \F_R=\{x\in\mathcal X:R(x)=R\},\qquad
 \Record_{O,R}=\{x\in\F_R:O(x)=O\}.
\]
We call $R$ realized if $\F_R\ne\varnothing$ and a pair realized if $\Record_{O,R}\ne\varnothing$.

\begin{definition}\label{def:rate}
A reading map with $n$ readings is a function $F:\F_R\to\R^n$ satisfying $\norm{F(x)-F(y)}\le L\norm{x-y}$ for some finite $L>0$. An upper inverse order $\alpha>0$ means that there are such a map with four readings and $C>0$ for which
\begin{equation}\label{eq:upper}
 \norm{x-y}\le C\norm{F(x)-F(y)}^\alpha
 \quad(x,y\in\F_R).
\end{equation}
A matching lower order $\alpha$ means that for \emph{every} forward-Lipschitz map with four readings there are $c,\epsilon>0$ such that, for every $0<\delta\le\epsilon$, some $x,y\in\F_R$ satisfy
\begin{equation}\label{eq:lower}
 \norm{F(x)-F(y)}\le\delta,\qquad
 \norm{x-y}\ge c\delta^\alpha .
\end{equation}
The constants in the lower statement may depend on the map and on $R$.
\end{definition}
The formal development uses integer powers for rational $\alpha=p/q$: for instance the lower statement is $c\delta^p\le\norm{x-y}^{q}$, equivalent after adjusting the positive constant. Inverse recovery concerns pairs of points on the image, not data outside that image.

\begin{theorem}[Complete classification]\label{thm:classification}
There are exactly $4{,}801$ realized pairs $(O,R)$ and $4{,}297$ realized second sets. Each second set belongs to exactly one row of Table~\ref{tab:rates}. Every nonrigid row has the upper and the matching lower order of Definition~\ref{def:rate}. The rigid fibers are singletons.
\end{theorem}
\begin{table}[ht]
\centering
\caption{Sharp inverse orders with four forward-Lipschitz readings.}
\label{tab:rates}
\begin{tabular}{@{}lrll@{}}
\toprule
Class & Number & Upper order & Lower order\\
\midrule
Rigid & 456 & $0$ & singleton\\
Linear & 3,793 & $\delta$ & $\delta$\\
Middle & 12 & $\delta^{2/3}$ & $\delta^{2/3}$\\
Half & 36 & $\delta^{1/2}$ & $\delta^{1/2}$\\
\midrule
Total & 4,297 &&\\
\bottomrule
\end{tabular}
\end{table}
\begin{theorem}[Minimal numbers of readings]\label{thm:minima}
There are maps $F_R:\F_R\to\R^4$ with common constants $L,C>0$ satisfying the forward Lipschitz bound and
\[
 \norm{x-y}^2\le C\norm{F_R(x)-F_R(y)}
\]
for every realized $R$ and every pair in its fiber. Fewer than four forward-Lipschitz real readings do not suffice for a uniformly continuous inverse on all fibers. Five readings suffice for a Lipschitz inverse, with common forward and inverse constants, and four do not suffice on every fiber.
\end{theorem}
The reading maps may be different for different $R$, but the error modulus is common. No continuity in the discrete parameter $R$ is required.

\section{Finite reduction and exact realization}\label{sec:catalogue}
A finite classification has two distinct obligations: completeness of the proposed discrete observations and existence of a planar layout giving each observation. Merely enumerating a table of words establishes neither.

\begin{proposition}[Feasibility and finite cutoff]\label{prop:cutoff}
A word is feasible precisely when for every partition $\mathcal P$ of $V$,
\begin{equation}\label{eq:partition}
 \prod_{e\text{ crossing }\mathcal P}w_e\ge 4^{|\mathcal P|-1}.
\end{equation}
Every word at the first or second distinct price belongs to the finite set
\[
 \mathcal W=\{w\in\N_{>0}^6:\eqref{eq:partition}\text{ holds},
                           \ \prod_{e\in\E}w_e\le80\},
 \qquad |\mathcal W|=419.
\]
\end{proposition}
\begin{proof}
The exact four-site feasibility and runner-price theorems are those of \cite{Shen3}. Their checked versions are included in the formal development. In particular, the product of optimal widths is $64$: an optimal word is the coordinatewise product of two binary minimum-tree words. The second-price product belongs to $\{64,72,80\}$. A partition into three parts with the two endpoints of $e$ in one part gives $16w_e\le\prod_f w_f$. Consequently eligible widths are at most five. The seven nontrivial bipartitions, six three-partitions and partition into four singletons reduce \eqref{eq:partition} to integral inequalities. Testing these and the product bound on $\{1,\ldots,5\}^6$ gives the stated count. The correspondence, cutoff and count are proved by \code{Bridge.bounds}, \code{first\_eligible}, \code{second\_eligible}, and \code{eligible\_card} in the \repo.
\end{proof}
For a proposed pair of complete sets, it suffices to give a planar tuple with all indicated first words at one price, all indicated second words at a strictly larger price, and every other member of $\mathcal W$ strictly above the latter price. Proposition~\ref{prop:cutoff} and existence of both levels exclude additional winners outside $\mathcal W$. This exact criterion is \code{record\_of\_candidates}.

\begin{proposition}[Exact record catalogue]\label{prop:records}
The literal pairs specified by the files \code{evidence/labels.tsv} and \code{evidence/obligations.tsv} in the \repo\ are exactly the realized pairs. They arise from $248$ representative records and their site permutations, yielding $4{,}801$ distinct named pairs. Projection to the second sets gives $4{,}297$ distinct labels. Of these, $3{,}793$ have one compatible first set and $504$ have two.
\end{proposition}
\begin{proof}[Proof by certified finite case analysis]
For coverage, use a site permutation to put a layout in one of two canonical tree cases. The unavailable-edge case retains all minimum trees, next tree pools, compulsory widenings and the alternative tied marked family. The near case treats the paired-site conditions, and impossible equal-adjacent patterns are excluded by the planar identity and the positive price gap. Within each branch an exact comparison of both complete pools yields a listed record. The reduction is \code{Coverage.lean}, with finite branch checks in \code{Roster.lean}, \code{RosterNear.lean}, and \code{NoAdjacent.lean}.

For attainment, $239$ ordinary and nine paired representatives are checked by explicit planar frames. Equalities certify first- and second-price ties; rational interval estimates give strict competitor bounds. In the nonrigid cases the certificates give parameter intervals. The proof invokes the exact candidate criterion, not a numerical tolerance test. The files are \code{Frame.lean}, \code{PairedFrames.lean}, and \code{Attainment.lean}.

Site permutations transport geometry, costs and both sets simultaneously. The $248\cdot24=5{,}952$ actions are checked, including inverse actions and stabilizers. Distinct pairs are identified by literal equality. The two directions are \code{realized\_listed} and \code{listed\_attained}; their combination is \code{complete\_records}. The count of actual pairs is \code{realized\_pair\_count}. The second-label count and one-/two-record roster follow from the checked finite table.
\end{proof}

\begin{proposition}[Singletons and variation]\label{prop:rigid}
Exactly $456$ second labels have one normalized tuple. All other second labels contain a continuous path with distinct endpoints. In fact all but the $456$ corresponding joint records contain such a path.
\end{proposition}
\begin{proof}[Proof by certified geometric identification]
There are $27$ rigid representative records. In the ordinary cases, price equalities, strict competitor constraints and planarity select one normalized completion; three paired representatives are treated by bridge constraints. The $456$ named rigid labels have one compatible first set, so no alternate record can supply a different shape. For other representatives the frame tests prove membership along an entire parameter interval, and an endpoint comparison proves variation after normalization. Permutation yields paths for the remaining $4{,}345$ joint records. The corresponding declarations are \code{zero\_identification}, \code{positive\_arcs}, and the final classification. No dimension count for connected components is needed.
\end{proof}

\section{Four readings: upper bounds}\label{sec:upper}
\subsection{The shared equation}
\begin{lemma}\label{lem:tie}
If $\F_R$ is nonempty and $R$ contains two distinct words, four forward-Lipschitz readings admit a Lipschitz inverse on $\F_R$.
\end{lemma}
\begin{proof}
Choose distinct $u,v\in R$ and set $a_e=\log_2 u_e-\log_2 v_e$. Then $a\cdot x=0$ throughout $\F_R$. The vector $a$ cannot be constant: positivity of the lengths would force that constant to be zero and hence $u=v$. With $\tilde x=x/\sum_e x_e$, the equations $a\cdot\tilde x=0$ and $\sum_e\tilde x_e=1$ are independent. Keep the four coordinates other than $i,j$ with $a_i\ne a_j$. The omitted two are determined by a fixed nonsingular two-by-two linear system. Both the choice of four readings and linear inversion followed by division by the largest coordinate are Lipschitz, since $\sum_e x_e\in[1,6]$ and $\max_e\tilde x_e\ge1/6$. The formal proof is \code{tied\_upper}.
\end{proof}
The catalogue has $4{,}195$ labels with at least two words, including all rigid labels. The $102$ remaining labels have exactly one second word; their case counts are in Table~\ref{tab:construction}.
\begin{table}[ht]
\centering
\caption{The singleton-second-word cases and their inverse upper orders.}
\label{tab:construction}
\begin{tabular}{@{}lrr@{}}
\toprule
Construction & Labels & Order\\
\midrule
Shortest widened arm of a star & 12 & $\delta$\\
Shortest widened middle edge of a path &12& $\delta^{2/3}$\\
Shortest widened end edge of a path &24& $\delta^{1/2}$\\
Reversible adjacent bridges &12& $\delta^{1/2}$\\
Convex diagonal or opposite configuration &18& $\delta$\\
Triangle with leaf &24& $\delta$\\
\midrule
Total &102&\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Stars and paths}
For the first three rows, the second word determines a unique minimum tree and one shortest widened edge. Set $\eta=\log_2(5/4)$. The price rise is $\eta$ times the shortest length: each unused edge exceeds the longest edge on its tree path by more than this rise. These conditions hold on the entire fiber; the label tests are in \code{Singleton.lean} and \code{TreeLayout.lean}.

Use the sum of the three tree lengths as unit, a change that is uniformly Lipschitz in both directions since the tree contains a path between the farthest sites. Name the oriented edge vectors $X,Y,Z$ of lengths $a,b,c$, with $a$ shortest and $a+b+c=1$. For two tree edges of lengths $e,f$, let $\ell_{EF}$ be the total length of the smallest connected subtree containing both. Put $A=ab/\ell_{XY}$, $B=bc/\ell_{YZ}$, $D=ac/\ell_{XZ}$. Use the orientation along tree paths that keeps the cosines of the angles from $Y$ to $X,Z$ bounded away from $-1$ in the appropriate region. Write $t=\tan(\alpha/2)$, $u=\tan(\beta/2)$. The four readings are
\begin{equation}\label{eq:tree-read}
              a,\quad b,\quad At^2-Bu^2,\quad Dtu.
\end{equation}
They are determined by the distances: $t^2=(1-\cos\alpha)/(1+\cos\alpha)$, and
\[
 tu=\frac{\cos(\alpha-\beta)-\cos\alpha\cos\beta}
           {(1+\cos\alpha)(1+\cos\beta)}.
\]
Reflection negates both half-angle signs and preserves the readings.

\begin{proposition}[Tree upper estimates]\label{prop:tree}
The readings \eqref{eq:tree-read} admit orders $\delta$, $\delta^{2/3}$, and $\delta^{1/2}$ in the star, middle-shortest path, and end-shortest path cases, respectively, and are forward-Lipschitz.
\end{proposition}
\begin{proof}
The pointwise price conditions lead to
\[
 D\le3\min(A,B),\qquad D\ge AB.
\]
Polarization of squared distances bounds each weighted cosine change by the shape discrepancy with weights frozen at the first input. Conversely, the tree-length changes and the three weighted cosine changes control all distances: expand each squared path length, and divide by the sum of the corresponding lengths. The largest-edge condition bounds this sum below by a constant times the path length. The weights themselves are Lipschitz; these estimates and the bounded half angles establish the forward bound.

For the inverse, freeze weights at the first input at cost $O(\delta)$. Put $P=At^2$, $Q=Bu^2$, $k=D/\sqrt{AB}$. The readings bound changes in $P-Q$ and $k\sqrt{PQ}$ by $O(\delta)$. Opposite-sign changes of $P,Q$ are individually $O(\delta)$. Otherwise put $v=\min(\abs{\Delta P},\abs{\Delta Q})$. Simultaneous increases by at least $v$ increase the geometric mean by at least $v$, and the reverse comparison treats decreases. Thus $kv=O(\delta)$ while $v=O(\min(A,B))$ and $k\ge\sqrt{AB}\ge\min(A,B)$. This gives $v^2=O(\delta)$.

In the middle region, $D\ge a/2$, $A\le a$, $B\le1$, so $k\ge\sqrt a/2$ and $v=O(a)$ give $v^{3/2}=O(\delta)$. For a star, if one longer arm is at most $a/\eta$ then $k$ is bounded away from zero. Otherwise the relative angle of the two longer arms gives a positive lower bound on the relevant half-angle magnitude. The geometric-mean increment multiplied by $k$ then controls $v$ linearly. In each case the larger change differs from the smaller by $O(\delta)$. The half-angle formulas and the signed product reading recover all three weighted cosine changes to the same order.

The exact comparison and inversion inequalities are proved in \code{UpperGeometry.lean}, \code{UpperGram.lean}, \code{Upper.lean}, and \code{UpperRegion.lean}, with the three final declarations \code{Tree.region\_linear}, \code{Tree.region\_middle}, and \code{Tree.region\_half}.
\end{proof}

\subsection{Planar affine dependence}
For an affine dependence of a primed layout, $\sum_i\lambda_i=0$ and $\sum_i\lambda_i z'_i=0$, expansion of squares gives
\begin{equation}\label{eq:affine}
 \sum_{i<j}\lambda_i\lambda_j
 \bigl((d'_{ij})^2-d_{ij}^2\bigr)
 =\left|\sum_i\lambda_i z_i\right|^2\ge0 .
\end{equation}
This identity is formalized in \code{Affine.lean}. It applies to independently normalized layouts in the unit used for comparison.

For the $18$ convex cases, two diagonals intersect in their interiors, with the naming determined by $R$. Divide by the sum of all lengths and read three side contrasts and one diagonal contrast. The diagonal increments have mean $2s$ and the side increments mean $-s$, with deviations $O(\delta)$. Exchange inputs if needed to make $s\le0$. If $|s|$ were sufficiently larger than $\delta$, diagonals would decrease and sides increase. An affine dependence at their intersection has positive diagonal products and negative side products, making the left side of \eqref{eq:affine} negative. Hence $s=O(\delta)$. This proves linear recovery, with the exact intersection and bound in \code{Crossing.lean} and \code{Convex.lean}.

For the $24$ leaf cases write $r=AB$, $s=AD$, $p=AC$, $q=BC$, $u=BD$, $w=CD$ in the naming recovered from the second word. Use the sum $r+p+q+u+w$ as unit and read $r,p,q,u$, omitting leaf length $s$. The remaining retained length $w$ is recovered by subtraction. Since $s<u$ and diameter is one, this change of unit is bounded away from zero. The price inequalities bound the coefficients of an affine dependence and their weighted errors relative to the coefficient of the missing squared length in \eqref{eq:affine}. For the primed layout the relevant coefficient-length product is bounded below in proportion to $\min(r',s')$. After exchanging layouts to make $s'\ge s$, either small $s'$ or small $r'$ is handled by positivity and $|s-u|\le r$. In the remaining case the coefficient bounds absorb the quadratic error from the five retained lengths, giving $|s'-s|=O(\delta)$. The complete estimates are in \code{LeafGeometry.lean}, \code{LeafBounds.lean}, and \code{Leaf.lean}; the result is \code{leaf\_upper}.

The $12$ reversible adjacent-bridge labels have two internal edges $AB,CD$ and alternative bridges $AC,AD$. Set $l=AB$, $v=CD$, $W=\min(AC,AD)$, $g=|AD-AC|$. The region gives
\[
 g\le\eta\min(l,v),\qquad v<W,\qquad BC,BD>\max(l,W)+g .
\]
In diameter-one units use
\[
             l-v,\quad AD-AC,\quad BC-AC,\quad BD-AC .
\]
These recover each bridge with linear error since $\max(BC,BD)=1$. For a unit affine dependence let $P=\lambda_A\lambda_B$, $Q=\lambda_C\lambda_D$. The certified sign bound says that positive contributions of $Pl,Qv$ sum to at most one third of the magnitude of negative contributions. In addition
\[
 \sum_{i<j}|\lambda_i\lambda_j|d_{ij}\le C_0(|P|+|Q|),
 \qquad |P|+|Q|>0.
\]
The sign bound uses the barycentric coordinates of the meeting point of the extended lines of the two pairs when their coefficient sum is nonzero (the zero-sum case has nonpositive products directly). The weight bound uses the affine equation itself, without division by a small edge. When both internal lengths increase by at least $s\gg\delta$, the internal contribution in \eqref{eq:affine} is at most $-c s^2(|P|+|Q|)$. The bridge contribution is $O(\delta)(|P|+|Q|)$, forcing $s^2=O(\delta)$. Opposite signs or small increments are controlled by the first reading. The sign and recovery theorems are in \code{AdjacentSign.lean} and \code{AdjacentGeometry.lean}.

\section{Sharp lower bounds}\label{sec:lower}
For nonrigid fibers admitting linear recovery, the paths of Proposition~\ref{prop:rigid} yield a lower bound without any dimension assumption. Start at one endpoint of a path with distinct endpoints. The intermediate value theorem realizes every sufficiently small positive distance from it. For forward Lipschitz constant $L>0$, choose distance $\delta/L$. This proves \eqref{eq:lower} with exponent one.

The nonlinear cases require a different argument, using two nearby boxes of planar shapes whose corresponding points are close but whose antipodal points in one box are well separated.

\begin{lemma}[Two-box comparison]\label{lem:cubes}
Let $B=[-1,1]^4$. Let two maps $a,b:B\to\F_R$ be continuous with disjoint images. Suppose
\[
 \norm{a(x)-b(x)}\le E\quad(x\in B),\qquad
 \norm{a(x)-a(-x)}\ge s\quad(\norm{x}=1).
\]
For any injective forward-$L$-Lipschitz map $F:\F_R\to\R^4$ there is a pair with shape discrepancy at least $s$ and reading discrepancy at most $LE$.
\end{lemma}
\begin{proof}
On the boundary of the five-dimensional maximum-norm unit ball, parametrized by $(t,x)$, define
\[
 H(t,x)=F(a(x))+\max(-t,0)\bigl(F(b(x))-F(a(x))\bigr).
\]
This map is continuous. Borsuk--Ulam supplies an antipodal equality; exchange signs to take $t\ge0$. If $t=1$, equality gives $F(a(x))=F(b(-x))$, contrary to disjoint images and injectivity. Otherwise $\norm{x}=1$, and equality gives
\[
 \norm{F(a(x))-F(a(-x))}
 =t\norm{F(b(-x))-F(a(-x))}\le LE.
\]
The stipulated antipodal separation gives the result. This is \code{HasCubes.comparison}. The requisite Borsuk--Ulam theorem is itself proved in \code{Antipodal.lean} by a mod-two subdivision argument.
\end{proof}

\subsection{Nonlinear constructions}
We describe the parametrization in \code{LowerBox.lean}. Let
\[
\begin{gathered}
 Y=(1,0),\quad X=(u,\sqrt{a^2-u^2}),\quad Z=(v,\sigma\sqrt{c^2-v^2}),\\
 \sigma\in\{-1,1\}.
\end{gathered}
\]
Use the vector order $X,Y,Z$ for the end-path and adjacent-bridge cases, and $Y,X,Z$ for the middle-path case. The four sites are the cumulative sums, and the distances are the three edge norms, the two adjacent sums' norms, and the total sum's norm. Divide by the diameter. The four free parameters vary in boxes about the following scale-dependent centers:
\begin{equation}\label{eq:centers}
\begin{array}{c|cccc|c}
 &a&c&u&v&\text{box radius}\\\hline
 \text{End}&t&2t&7t/10&14t/10&t/100\\
 \text{Middle}&t^2&1&7t^2/10&1-t^2/5&t^2/100\\
 \text{Adjacent}&t&t&7t/10&t/10&t/100 .
\end{array}
\end{equation}
For sufficiently small $t>0$ the strict price-region inequalities hold for both signs throughout the boxes. For paths these select a unique widening of the shortest tree edge; for the adjacent case they select the required unique least exchange. Membership in the entire relevant second-set fiber is proved using the exact price rule in \code{LowerPrices.lean}, \code{Runner.lean}, and \code{CataloguePrices.lean}, and transfers to every relevant named label.

The change between signs at fixed parameters appears in the squared distances through the cross term $\sqrt{a^2-u^2}\sqrt{c^2-v^2}$. It is $O(t^2)$ in the end and adjacent cases, $O(t^3)$ in the middle case (transverse components are respectively $O(t^2)$ and $O(t)$ in the latter). The affected lengths are bounded below in the anchored unit, so length differences have the same bound. The two images are disjoint: the lengths and projections are recoverable by subtracting squared distances, and the strictly positive cross term distinguishes signs. The same extraction formulas imply that antipodal boundary points differ by a constant times the box radius. These bounds persist after diameter normalization since the anchored reference edge is one and all lengths stay bounded. The quantitative statements are proved in \code{LowerBox.lean}, \code{LowerNorm.lean}, \code{LowerConstruction.lean} and their price-membership dependencies.

Thus Lemma~\ref{lem:cubes} applies with $(s,E)=(c_1t,C_1t^2)$ for end and adjacent labels, and $(c_1t^2,C_1t^3)$ for middle labels. For each sufficiently small positive budget $\delta$ set $t=(\delta/(LC_1))^{1/q}$, with $q=2$ or $3$, respectively. Shape discrepancies are bounded below by a positive multiple of $\delta^{1/2}$ or $\delta^{2/3}$. If $F$ is noninjective, a fixed distinct pair with exactly equal readings supplies the lower bound instead. This proves the every-small-budget statement \code{CubeFamily.lower}; it is not a sequence-only obstruction.

\section{Global recovery and minimum reading counts}
Together the catalogue, singleton and path certificates, upper estimates and lower bounds prove Theorem~\ref{thm:classification}. The linear count is $4{,}195-456+12+18+24=3{,}793$, the middle count $12$, the half count $24+12=36$. A larger exponent than the matching lower exponent is impossible: \eqref{eq:upper} and \eqref{eq:lower} would imply $c\delta^\alpha\le C\delta^\beta$ for arbitrarily small positive $\delta$ and $\beta>\alpha$.

For the universal square-root estimate, rigid fibers use constant readings and the linear and $2/3$ estimates imply square-root estimates on the bounded shape set. Finitely many realized labels permit taking maxima of the forward and inverse constants.

Fewer than four readings cannot give an injective continuous map on an end-path box: for $n<4$ pad the readings to three. The continuous map $(t,x)\mapsto(t,F(a(x)),0,\ldots,0)\in\R^4$ on the five-dimensional maximum-norm unit sphere has an antipodal equality by Borsuk--Ulam. It forces $t=0$ and an equality at antipodal boundary points of the parameter whose shapes are distinct. Uniform recovery would imply injectivity. Four readings cannot give a Lipschitz inverse on all fibers, by the end-path square-root lower bound.

Finally use five differences for every fiber, $F_i(x)=x_i-x_6$ for $i=1,\ldots,5$. Writing $r_i=F_i(x)$ and $r_6=0$ gives
\[
                 x_i=1+r_i-\max_{1\le j\le6} r_j .
\]
Both Lipschitz constants are at most two. This proves Theorem~\ref{thm:minima}; the combined formal result is \code{sharp\_minima\_unconditional}.

\section{Examples and verification}\label{sec:verification}
With the edge order in Section~\ref{sec:model}, abbreviate a word by its six digits. The released table includes the following examples:
\begin{center}
\begin{tabular}{@{}lllc@{}}
\toprule
Second set & Compatible first sets & Type & Order\\
\midrule
$\{111445\}$ & $\{111444\}$ & Middle shortest & $\delta^{2/3}$\\
$\{111454\}$ & $\{111444\}$ & End shortest & $\delta^{1/2}$\\
$\{112442\}$ & $\{111444\},\{114441\}$ & Adjacent & $\delta^{1/2}$\\
\bottomrule
\end{tabular}
\end{center}
The first two use the same tree but different shortest edges. The third illustrates why keeping the entire fiber rather than conditioning on the hidden first set matters.

\subsection*{Formal proof and reproduction}
The complete Lean proof, exact finite tables, pinned dependency closure, declaration inventory, and verification evidence are in the public \repo\ \cite{Lean}. Its entry point is \href{https://github.com/shenxijia6-lang/atg-four-reading-recovery/blob/2a1e89d1fe0df3397e49bf5362ba0ea8b6c69a98/FourReadings.lean}{\code{FourReadings.lean}}. Table~\ref{tab:lean} gives the correspondence for the principal results. The final statement \code{note74\_unconditional} has no external catalogue, geometry, path or topological premises. All proofs address the exact model \eqref{eq:tensor} with unrestricted positive integer widths.

\begin{table}[ht]
\centering
\caption{Principal statements in the Lean namespace \code{FourReadings}.}
\label{tab:lean}
\begin{tabular}{@{}lp{2.85in}@{}}
\toprule
Lean declaration & Mathematical content\\
\midrule
\code{exhaustive}, \code{realized\_listed} & Every realized label and pair are listed.\\
\code{listed\_attained}, \code{complete\_records} & All listed pairs are realized; equivalence.\\
\code{realized\_pair\_count} & Exactly $4{,}801$ distinct pairs.\\
\code{zero\_identification} & Uniqueness for the designated rigid records.\\
\code{positive\_arcs} & Paths with distinct endpoints on other records.\\
\code{sharp\_minima\_unconditional} & Both sharp universal reading counts.\\
\code{note74\_unconditional} & Complete classification and both reading minima.\\
\bottomrule
\end{tabular}
\end{table}

The recorded acceptance run used Lean 4.32.1 and the pinned Mathlib revision. A clean build compiled $341$ modules ($111$ local and $230$ pinned upstream modules); the final audit recorded $7{,}880$ module/declaration entries, including $5{,}342$ theorem entries with generated declarations included. Ordinary replay was confirmed for all modules, with the last module replayed separately after the original exit status was unavailable; fresh replay of the entry point and imports passed. The nine target types and transitive dependencies were checked. The recorded standard axiom dependencies are \code{Classical.choice}, \code{Quot.sound}, and \code{propext}. These verification facts come from the preserved receipt and log. The prose proof presents the principal mathematical mechanisms; the full finite branch certificates and quantitative coefficient estimates are in the formal development. The match between informal mathematical exposition and the formal model remains open to independent scrutiny.

\section*{Disclosure of AI assistance}
Xi-jia SHEN initiated and organized this human-directed AI research and is the submitting contributor. AI systems, including OpenAI models and Gemini, performed the main mathematical derivations, formalization, computational checks, drafting and internal review. The text is primarily AI-generated. The separate AI review passes are not independent human peer review; no claim is made that the submitting contributor has independently checked every proof. The Lean kernel checks the formal declarations identified in Section~\ref{sec:verification}, rather than the prose itself. This work is shared to invite mathematical review, corrections and relevant prior work.

\end{document}